\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=0.97in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,hyperref}
\definecolor{inkblue}{HTML}{18506C}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
pdftitle={Recurring minimizers for additive tuples in a prime cyclic group}}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\title{Recurring minimizers for additive tuples\\ in a prime cyclic group}
\author{Proposed proofs for independent verification}
\date{24 November 2026}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000056}{\underline{Proofs and People project P000056}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}\noindent
Which subsets of a prime cyclic group contain the fewest solutions of
\(x_1+\cdots+x_k=y\) as \(k\equiv1\pmod p\) varies?
For triples, rank the coprime positive gap pairs \(u<v\) by increasing
\((u^2+uv+v^2,uv(u+v))\). For each fixed rank \(j\), the associated
triple is the unique minimizing affine class with natural density exactly
\(2^{-j}\) at every sufficiently large prime. Allowing the classes to vary
with the prime, the total number of nonprogression triple classes that
fail to recur for primes in \([X,2X]\) is \(O(X^{3/2})\). For every fixed
set size \(a\ge3\), at least \(\Omega_a(p^{1-1/a})\) different classes recur.
We give an effective criterion for infinite recurrence for all \(p,a\)
and for occurrence even once when \(\min(a,p-a)\le5\). Inequivalent sets
eventually have distinct counts. These results address Problem~7 and
answer Problem~8 of Chervak, Pikhurko and Staden.
\end{abstract}

\section{The question and the answers}
For \(A\subset\mathbb F_p\) define
\[
 s_k(A)=\#\{(x_1,\ldots,x_k)\in A^k:x_1+\cdots+x_k\in A\}.
\]
For \(k=1+pm\), a simultaneous affine change of variables preserves this count. One can therefore compare the affine classes of sets of a given size \(a\). A class \emph{recurs} if it attains the minimum for infinitely many positive integers \(m\). Frequencies below are natural densities in \(m\). Throughout, an exponent giving a single occurrence is required to have \(m\ge1\); allowing \(k=1\) makes every set a minimizer at that exponent.

For triples it is possible to tell how often a fixed shape wins just by inspecting its two gaps. The prime must be sufficiently large for that shape. The order of limits matters: first fix the prime, then measure frequency as \(m\to\infty\). The other main result counts exceptions even among shapes that vary with the prime (Section~\ref{sec:density-one}).

For a concrete consequence, take triples of integers, normalize the gaps to coprime positive integers, reduce modulo \(p\), and let \(m\) vary. The following frequencies are exact at every sufficiently large prime. The threshold on \(p\) may depend on the row.
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
Representative & Consecutive gaps & Frequency as unique minimizing class\\ \midrule
\(\{0,1,2\}\)& \((1,1)\)&0\\
\(\{0,1,3\}\)& \((1,2)\)&\(1/2\)\\
\(\{0,1,4\}\)& \((1,3)\)&\(1/4\)\\
\(\{0,2,5\}\)& \((2,3)\)&\(1/8\)\\
\(\{0,1,5\}\)& \((1,4)\)&\(1/16\)\\
\(\{0,1,6\}\)& \((1,5)\)&\(1/32\)\\ \bottomrule
\end{tabular}
\end{center}
The computer-assisted result reported later uses the order of radii at the particular prime. When there are at least two nonprogression classes, the two smallest radii share the last frequency in the certified list.

\subsection*{How the question arose}
At \(k=2\), the count is the number of Schur triples \((x,y,x+y)\) in a set. Its vanishing is the sum-free condition. Huczynska, Mullen and Yucas~\cite{HMY} studied the possible counts for a set of given size. Samotij and Sudakov~\cite{SS} studied the minimum and determined its equality cases in prime order when the minimum is positive. Bajnok's Problem~G.48~\cite{Bajnok} asks about an arbitrary number of summands in a finite abelian group.

An earlier result of Lev~\cite{Lev} puts intervals at the center of this question: for independently specified sizes of the summand sets and the target set in prime order there is an extremal arrangement by intervals. Pollard's truncated representation inequalities~\cite{Pollard} underlie the rearrangement argument. The revised paper of Chervak, Pikhurko and Staden~\cite{CPS} explicitly credits Lev for the interval argument and Samotij and Sudakov for its independent rediscovery. When all sets must coincide and \(k-1\) is invertible modulo \(p\), one can translate the interval to realize the favorable relative displacement. When \(p\mid k-1\), translating the set moves the sum and its target by the same amount. That freedom disappears.

In this exceptional case Chervak, Pikhurko and Staden~\cite[Theorem~5]{CPS} proved eventual uniqueness of the progression for even \(a,k\). With either parameter odd, they showed that \(\{0,\ldots,a-2,a\}\) wins infinitely often, and loses infinitely often if there are at least three affine classes. Their comparison already isolates the leading cosine for this particular class~\cite[eq.~(21)]{CPS}. Their Problem~7 asks which classes of \(a\)-sets win at least once or infinitely often, for \(3\le a\le p-3\). Problem~8 asks whether the minimizing class is eventually unique.

A different literature explains what one can conclude once the scores have been written as recurrence sequences. Bell and Gerhold~\cite{Bell} proved existence results for the density of a positivity set. Kelmendi~\cite{Kelmendi} gave an algorithm to approximate this density and showed that for a diagonalizable recurrence it is zero exactly when the positivity set is finite. For simultaneous conditions, Theorem~6.4 of Almagor, Karimov, Kelmendi, Ouaknine and Worrell~\cite{AKKOW} already gives decidability of infinite recurrence for the sign patterns needed here. Recovering the actual sets from these general results requires understanding the algebraic relations between their Fourier coefficients.

\subsection*{A guide to the proofs}
Each nonzero Fourier coefficient has a size and an angle. At a large exponent its size determines the scale of its contribution and its angle determines the sign. For triples the largest size distinguishes the affine classes. When their leading angles are independent, the class with the first negative cosine wins. This explains the powers of two; the work is proving the independence and identifying the order of the classes.

Sections~\ref{sec:shorttriples} and~\ref{sec:density-one} do this by representing a triple by the trinomial \(1+X^u+X^v\). A relation among the angles would impose a relation among the prime-ideal valuations of its factors at a primitive \(p\)-th root of unity. A lower bound for the norm gives a large total valuation, while a resultant bounds how much of it can be shared with another factor. Averaging over primes is possible because one integer resultant bounds the product of the overlaps over \emph{all} the primes in the interval.

Section~\ref{sec:torus} proves eventual distinction of the counts and gives a finite recurrence test for every \(p,a\). Section~\ref{sec:finite} treats single occurrences for small cardinalities, and Section~\ref{sec:fixed-general} also treats short targets at larger cardinalities. Sections~\ref{sec:four-shapes}--\ref{sec:many-shapes} show how factorization extends the results to larger sets and explain how two asymmetric five-sets can have the same leading angle. Sections~\ref{sec:two-phases}--\ref{sec:growing-phases} give further independence results and the finite certificate.

\section{A finite criterion for recurring minimizers}\label{sec:torus}

Fix an odd prime \(p\), an integer \(0<a<p\), and a list \(\mathcal C\) of
representatives of the affine classes of \(a\)-subsets of \(\mathbb F_p\).
Write \(k=1+pm\), with \(m\ge1\). Put \(\zeta=e^{2\pi i/p}\) and
\[
 z_{A,r}=\sum_{x\in A}\zeta^{rx}\qquad(1\le r<p).
\]
These numbers are nonzero, since the only rational linear relation between
\(1,\zeta,\ldots,\zeta^{p-1}\) is a multiple of their sum. Fourier
inversion gives the following formula of Chervak, Pikhurko and Staden
\cite[eqs.~(13)--(14)]{CPS}:
\[
 p\,s_{1+pm}(A)-a^{pm+2}
       =\sum_{r=1}^{p-1}|z_{A,r}|^2 (z_{A,r}^{p})^{m}.
 \tag{*}\label{eq:cpspowers}
\]
For each \(A\), collect equal bases \(\beta=z_{A,r}^{p}\) on the right
and call their combined positive coefficient \(c_A(\beta)\). Give every
other base coefficient zero.

\paragraph{Why different affine classes can be distinguished.}
If \(z_{A,r}/z_{B,s}\) is a root of unity, it belongs to
\(\mathbb Q(\zeta)\), whose roots of unity are \(\pm\zeta^j\).
For a positive sign, the indicator functions of \(rA\) and \(sB+j\)
have a difference whose Fourier coefficient at \(1\) vanishes. This
difference is constant by the cyclotomic relation, and its sum is zero.
Thus \(rA=sB+j\). For a negative sign the sum of the two indicators
would be constant, which would require \(p\mid 2a\).
Consequently the sets of bases belonging to distinct representatives are
disjoint. Among all the collected bases the quotient of two distinct
ones is never a root of unity: if \((z_{A,r}/z_{B,s})^p\) were torsion,
then the ratio itself would be torsion, hence a power of \(\zeta\), and
the two bases would already be equal.

In particular every pairwise difference in~\eqref{eq:cpspowers} is a
nonzero simple, nondegenerate linear recurrence. By the
Skolem--Mahler--Lech theorem it vanishes for only finitely many \(m\)
\cite{SML}. There are only finitely many pairs. Hence for all sufficiently
large \(k\equiv1\pmod p\), \emph{every two inequivalent sets have
different counts}. In particular there is a unique minimizing affine
class. This answers Problem~8 of~\cite{CPS}.

\paragraph{The test.}
Let \(D\) be the finite set of collected bases and put
\(u_\beta=\beta/|\beta|\) for \(\beta\in D\). Compute the integer lattice
\[
 \mathcal L=\left\{h\in\mathbb Z^D:
                    \prod_{\beta\in D}u_\beta^{h_\beta}=1\right\},
 \qquad
 T=\left\{x\in (S^1)^D:
             \prod_{\beta\in D}x_\beta^{h_\beta}=1
             \text{ for every }h\in\mathcal L\right\}.
\]
For \(A\ne B\) put \(d_{BA}(\beta)=c_B(\beta)-c_A(\beta)\),
\(R_{BA}=\max\{|\beta|:d_{BA}(\beta)\ne0\}\), and
\[
 H_{BA}(x)=\sum_{|\beta|=R_{BA}}d_{BA}(\beta)x_\beta,
 \qquad
 \mathcal U_A=\{x\in T:H_{BA}(x)>0\text{ for every }B\ne A\}.
\]
The functions are real on \(T\), by complex conjugation and density of
the powers of \(u=(u_\beta)_{\beta\in D}\).

\medskip\noindent\textbf{Recurrence criterion.}
\emph{A class \(A\) minimizes for infinitely many \(m\) if and only if
\(\mathcal U_A\ne\varnothing\). The natural density of those \(m\) is the
normalized Haar measure of \(\mathcal U_A\) in \(T\), which is positive
whenever the class recurs. The criterion is effective for every \(p,a\).}

\begin{proof}
Each nonzero leading sum
\(R_{BA}^m H_{BA}(u^m)\) is itself a nondegenerate power sum. The
growth theorem for nondegenerate recurrences with algebraic coefficients
\cite[Theorem~2]{Power}, obtained from the subspace theorem, says that
for every \(0<r<R_{BA}\) its absolute value exceeds \(r^m\) for all
sufficiently large \(m\). Choose \(r\) strictly larger than the modulus
of every omitted base with nonzero coefficient. The absolute value of the
omitted sum is then \(o(r^m)\). (If no term was omitted the signs agree
identically.) Thus for all sufficiently large \(m\) the sign of every
full comparison agrees with the sign of its leading sum. The use of this
growth estimate matters near a zero of \(H_{BA}\); mere density of the
phases would establish only the sufficient direction.

By the Kronecker--Weyl theorem (see also Weyl's character criterion~\cite{Weyl}) the powers of \(u\) are dense in \(T\).
They are equidistributed for normalized Haar measure there, since the mean
of each nontrivial character along these powers is zero by summing a
geometric series. Every nonempty relatively open set has positive measure.
To compute the visit frequency it remains to show that the boundary has
measure zero. The group \(T\) is a closed subgroup of a finite-dimensional
torus, with finitely many connected components. Two distinct characters
\(x\mapsto x_\beta\) occurring together in a leading sum remain distinct
on the identity component. Otherwise their quotient would have finite
image on \(T\), making \(u_\beta/u_\gamma=\beta/\gamma\) torsion, since
the two moduli coincide. Distinct characters are linearly independent
on the identity component and on any of its translates after multiplying
by nonzero constants. Thus \(H_{BA}\) is a nonzero real analytic
function on each component. Its zero set has Haar measure zero, and the
boundary of \(\mathcal U_A\) lies in a finite union of such zero sets.
Equidistribution proves the density assertion.

All coefficients and phases are algebraic. A basis of \(\mathcal L\)
can be computed by Masser's bound, as explained in
\cite[Theorem~3.1 and Corollary~3.2]{OW}. A basis suffices in the
definition of \(T\). Writing unit complex numbers in real and imaginary
parts, negative powers become powers of their conjugates. Nonemptiness
of \(\mathcal U_A\) is therefore a finite feasibility test for real
polynomial equations and strict inequalities with real algebraic
coefficients.
\end{proof}

\section{An effective test for a single occurrence at small cardinalities}
\label{sec:finite}

The preceding proof does not compute a last exceptional exponent. We give
a test for \emph{at least one} occurrence for every prime when
\(\min(a,p-a)\le5\). A genuine single occurrence here means \(m\ge1\):
at the degenerate value \(m=0\) every set has count \(s_1(A)=a\).

Two subsets of \(\mathbb F_p\) are called \emph{homometric} if their
multisets of directed differences agree. For equal cardinalities,
\(|z_{A,r}|=|z_{B,s}|\) is equivalent to homometry of \(rA\) and \(sB\):
expanding the squared moduli makes the difference of their difference
tables a rational relation between the powers of \(\zeta\), and its
coefficient sum is zero. Directed differences and unordered cyclic
distances determine each other for odd \(p\).

If a subset is determined by its difference multiset up to translation
and reflection, every frequency attaining its largest modulus is obtained
from one of them at the level of sets by translation or reflection.
Consequently the entire leading sum for that class has the form
\[
     h\rho^{pm+2}\operatorname{Re}(\eta^m),\qquad
     \rho=\max_r |z_{A,r}|,\quad
     \eta=(z_{A,r_0}/\rho)^p,
\]
where \(h\) is the number of attaining frequencies and
\(r_0\) is one such frequency. Indeed the translations disappear on
raising to the \(p\)-th power and the terms occur in conjugate pairs.
Moreover no inequivalent class can share this radius, since matching
moduli would give homometric dilates.

This reconstruction property holds for triples. To see it, let
\(u,v,w\) be the three directed steps around a triangle, with
\(u+v+w=0\). The difference table determines the three steps up to
permutation and individual changes of sign. A sign change on a
nonempty proper subset cannot preserve sum zero: as \(p\) is odd, the
subset itself would sum to zero, forcing a step to be zero. Cyclic
permutation of the steps gives a translation, and exchanging their order
gives a reflection up to translation. For four points the classification
of Rosenblatt and Berman (Rosenblatt~\cite[Theorem~3.9]{Rosenblatt}, as credited in~\cite{EJ}) gives the property for prime \(p\ne13\); for
five points it holds at every relevant prime by Erickson and Jones
\cite[Section~1 and Theorem~4.1]{EJ}. Indeed their seven exceptional
families require ambient order divisible by \(2\) or \(5\). In the
exceptional four-point case modulo 13 the two homometric shapes
\(\{0,1,4,6\}\) and \(\{0,2,3,7\}\) are dilates by \(7\). These are
perfect difference sets: their twelve nonzero directed differences each
occur once. This class has constant nontrivial modulus \(\sqrt3\).
Every other class has larger maximum modulus since all have the same
mean squared nontrivial modulus by Parseval, and equality would force
the same difference table. Thus the class with a potentially more
complicated leading sum always has smaller radius in a comparison.
All these conclusions transfer to complementary sizes, since taking a
complement negates every nontrivial Fourier coefficient. Sizes at most
two have a single affine class.

It follows that in each comparison of two different classes in this
range the terms of largest radius come from just one class, and reduce
to the one cosine above. If \(\eta\) is torsion then
\(z_{A,r_0}/\overline{z_{A,r_0}}\) is a root of unity. The cyclotomic
argument applied to \(r_0 A,-r_0 A\) shows this ratio is a power
of \(\zeta\). Hence \(\eta^2=1\) and \(|\operatorname{Re}(\eta^m)|=1\).
Otherwise the effective Baker--Wüstholz bound \cite{Baker} for
\(|(\eta^2)^m-(-1)|=2|\operatorname{Re}(\eta^m)|\) gives a computable
\(C>0\) and \(c>0\) with \(|\operatorname{Re}(\eta^m)|\ge c m^{-C}\)
for \(m\ge2\). The remaining terms, after division by \(\rho^{pm+2}\),
are bounded by \(C' q^m\) with computable \(C'\) and \(q<1\).
One can therefore find an explicit integer \(M\) beyond which all
comparisons have their leading signs. Apply the torus test and evaluate
\eqref{eq:cpspowers}, or equivalently the original finite convolution,
for \(1\le m\le M\). These two finite tests together decide membership
in the at-least-once list for \(\min(a,p-a)\le5\).

\section{The progression at every admissible exponent}

Let \(p\) be an odd prime, let \(3\le a\le p-3\), and take
\(k=1+mp\) with \(m\ge1\). Among the \(a\)-subsets of \(\mathbb F_p\),
the arithmetic progressions are exactly the minimizers of \(s_k\) if
both \(a\) and \(k\) are even. In every other parity they are exactly
the maximizers. In particular, for odd \(a\) a progression never
occurs as a minimizer, even at a single admissible exponent. This
removes the large-\(k\) condition in the progression parts of
\cite[Theorem~5]{CPS}.

\begin{proof}
Put \(q=k-1\), \(I=\{0,\ldots,a-1\}\), and let convolution use
counting measure. Set
\[
  D_A=\mathbf1_A*\mathbf1_{-A},\qquad H_A=\mathbf1_A^{*q}.
\]
Conditioning on the sum of the first \(q\) entries gives
\(s_k(A)=\langle D_A,H_A\rangle\).
Write \(x\prec y\) if \(x,y\) have equal sum and every sum of
the \(j\) largest entries of \(x\) is at most its counterpart for \(y\).
Pollard's convolution inequality~\cite{Pollard}, in the form of \cite[Theorem~9]{CPS},
gives
\[
                      D_A\prec D_I,\qquad H_A\prec H_I .
\]
Indeed its left-hand truncated sums are \(\sum_i\min(x_i,r)\);
subtracting these from the equal total sums and minimizing
\(jr+\sum_i(x_i-r)_+\) over nonnegative integers \(r\) gives the
top-\(j\) inequalities. For the difference kernel the two interval
factors may be translated independently without changing the sorted
profile. These inequalities also follow from Lev's rearrangement
theorem~\cite{Lev}.

Write \(h=(p-1)/2\). The function \(D_I\) decreases weakly with
circular distance from the residue \(0\). We claim that \(H_I\) is
strictly decreasing with this distance if \(m(a-1)\) is even, and
strictly increasing if \(m(a-1)\) is odd. To see the centre, put
\(J=D_I\) and \(u=\lfloor q/2\rfloor\). Since
\(\mathbf1_I*\mathbf1_I\) is \(J\) translated by \(a-1\), we have
\(H_I=J^{*u}*f\), where \(f\) is the translate by \(u(a-1)\)
of the point mass at \(0\) for even \(q\), or of \(\mathbf1_I\)
for odd \(q\). On the real circle \(\mathbb R/p\mathbb Z\) its
geometric centre is \(q(a-1)/2\), equal to \(0\) or its antipode
\(p/2\) according to the stated parity. In the second case the centre
lies between two residues. Thus either \(f\) or \(-f\), respectively,
has a nonconstant, weakly decreasing radial profile about \(0\).

For strictness let \(b=\min(a,p-a)\). Counting overlaps of intervals,
or of their complements when \(a>p/2\), gives
\[
       J=\max(2a-p,0)\,\mathbf1
                +\sum_{s=0}^{b-1}\mathbf1_{[-s,s]} .
\]
Every displayed kernel preserves weakly decreasing radial profiles.
Indeed, for a radial profile \(g\), the difference between the values
of \(\mathbf1_{[-s,s]}*g\) at \(j,j+1\) equals
\(g(j-s)-g(j+s+1)\). For \(0\le j<h\) the circular distance of
\(j-s\) from \(0\) is at most that of \(j+s+1\).
Let \(d_j=g(j)-g(j+1)\), for \(0\le j<h\). The singleton summand of
\(J\) preserves each positive \(d_j\); the \([-1,1]\) summand
propagates it to each adjacent index in \(\{0,\ldots,h-1\}\).
In fact the latter summand contributes \(d_{j-1}+d_j+d_{j+1}\),
where \(d_{-1}=-d_0\) and \(d_h=0\). Since \(u\ge h\), iteration
from a nonconstant initial profile makes every radial difference
strictly positive. This proves the claim.

Choose \(\epsilon=1\) in the decreasing case and \(\epsilon=-1\)
in the increasing case. Both \(D_I\) and \(\epsilon H_I\) are
decreasing in the same radial order. Negation preserves majorization.
Writing \(x^\downarrow\) for decreasing rearrangement, the rearrangement
inequality and partial summation give
\[
 \epsilon s_k(A)\le
 \langle D_A^\downarrow,(\epsilon H_A)^\downarrow\rangle\le
 \langle D_A^\downarrow,(\epsilon H_I)^\downarrow\rangle\le
 \langle D_I^\downarrow,(\epsilon H_I)^\downarrow\rangle
 =\epsilon s_k(I).
\]
If \(A\) is not a progression then \(D_A(x)\le a-2\) at every
\(x\ne0\): an overlap of size \(a-1\) says that the indicators along
the cycle of step \(x\) have exactly one run of ones. Since
\(D_I(0)=a\) and \(D_I(\pm1)=a-1\), the top-three inequality for
\(D_A\prec D_I\) is strict. The third entry of \((\epsilon H_I)^\downarrow\)
is strictly larger than the fourth, by the radial claim. Partial
summation now makes the last inequality strict. All progressions have
the same value by affine invariance. Finally, \(m(a-1)\) is odd exactly
when \(a,k\) are both even.
\end{proof}

\subsection{Centrally symmetric sets at all exponents}
There exists an absolute \(p_0\) such that the following holds for
every prime \(p>p_0\) and every
\[
             4\le a\le \frac{\log p}{4\log\log p}.
\]
At every \(k=1+mp\), \(m\ge1\), a centrally symmetric \(a\)-set
minimizes \(s_k\) if and only if it is a progression and \(a,k\)
are both even. For \(a=3\) the same conclusion holds for every
\(p\ge7\), since the centrally symmetric triples are the progressions.
In particular, the stated classification applies to every fixed
cardinality for all sufficiently large primes.

\begin{proof}
Write \(h=\lfloor a/2\rfloor\) and \(d=a-1\). Translate a centrally
symmetric \(A\) to have centre zero; its nonzero elements consist of
\(h\) pairs \(\pm x_i\). Partition \([0,p)^h\) into \(N^h<p\)
equal boxes, where \(N=\lfloor(p-1)^{1/h}\rfloor\). Two of the \(p\)
multiples of \((x_1,\ldots,x_h)\) occupy the same box. Their difference
gives a nonzero frequency \(r\) with
\(\|rx_i/p\|_{\mathbb R/\mathbb Z}\le1/N\) for every \(i\).
Thus for some absolute constant \(C\) the real Fourier coefficient
of \(\mathbf1_A\) at this frequency is at least
\[
                 L:= a-Ca p^{-2/h}.
\]
Indeed \(1-\cos(2\pi x)\le 2\pi^2 x^2\) and
\(N\ge p^{1/h}/3\) in the stated range for all large \(p\).

For comparison choose \(X_1,\ldots,X_d\) independently and uniformly
in \(\mathbb F_p\). With positive probability \(B=\{0,X_1,\ldots,X_d\}\)
has size \(a\) and, at each frequency \(s\ne0\), some \(i\) has
\(\|sX_i/p\|_{\mathbb R/\mathbb Z}\ge p^{-1/d}/8\).
In fact the total failure probability is at most
\[
 \binom a2/p+p\big(p^{-1/d}/4+1/p\big)^d<1 .
\]
Let \(z_{B,s}=\sum_{x\in B}\exp(2\pi i sx/p)\).
The exact formula
\(
 a^2-|z_{B,s}|^2=4\sum_{\{x,y\}\subset B}\sin^2(\pi s(x-y)/p)
\)
and the pair \(0,X_i\) show that
\[
              |z_{B,s}|\le U:=a-ca^{-1}p^{-2/d}
                       \qquad(s\ne0)
\]
for an absolute \(c>0\), which we may take less than one.
Since \(2/h-2/d\ge1/a\) and
\(p^{1/a}\ge(\log p)^4\), we have uniformly
\[
          L/U\ge 1+c' a^{-2}p^{-2/d}
\]
with an absolute \(c'>0\) for large \(p\). If \(e=pm+2\), this
gives \((L/U)^e>2p\), since
\(p^{1-2/d}/a^2\ge p^{1/3}/a^2\gg \log p\).

Use Fourier inversion in the form
\(
 p s_{1+pm}(B)-a^e=\sum_{s\ne0}|z_{B,s}|^2 z_{B,s}^{pm}.
\)
The absolute value of the right-hand side is at most \((p-1)U^e\).
For \(A\) all Fourier coefficients are real. When \(m\) is even,
the corresponding sum is at least \(L^e\). When \(m\) is odd and
\(a\) is odd, zero belongs to the centred \(A\), so each coefficient
is at least \(1-2h=2-a\). Thus the sum for \(A\) is at least
\(L^e-(p-1)(a-2)^e>(p-1)U^e\), using \(a-2<U\).
In both cases \(s_{1+pm}(A)>s_{1+pm}(B)\).
The remaining case has even \(a\) and odd \(m\), and the preceding
progression theorem gives exactly the claimed minimizers.
\end{proof}

\section{How many triple shapes recur?}\label{sec:uniform-triples}\label{sec:shorttriples}

There are absolute constants \(c,c'>0\) with the following property. For
each sufficiently large prime \(p\), every primitive integer triple
\(T=\{0,u,v\}\) with \(0<u<v\le c p^{1/3}\), \(\gcd(u,v)=1\), and
\(v\ne2u\), reduces to a uniquely minimizing affine class for a positive
density of the exponents \(k=1+pm\). In fact, if exactly \(j-1\)
nonprogression classes have larger Fourier radius than \(T\), this
density in \(m\) is \(2^{-j}\). At least \(c'p^{2/3}\) different
classes recur.

\paragraph{Localizing the large Fourier coefficients.}
Write \(\zeta=e^{2\pi i/p}\) and let the radius of \(A\) be
\(\max_{r\ne0}|\sum_{x\in A}\zeta^{rx}|\).
Fix a target of diameter at most \(D\). Its coefficient at \(r=1\)
has squared modulus at least \(9-O(D^2/p^2)\), by the identity
\[
  9-\left|\sum_{x\in A}\zeta^{rx}\right|^2
  =4\sum_{\{x,y\}\subseteq A}\sin^2\!\left(\pi r(x-y)/p\right).
\]
Consequently any class of at least this radius can be dilated at a
maximizing frequency and translated so its three representatives lie in
an integer interval of length \(H=O(D)\). Indeed
\(|\sin(\pi b/p)|\ge 2|b|_p/p\), where \(|b|_p\) is the least absolute
residue. Translating the minimum to zero and dividing by the integer
gcd gives a primitive representative of diameter at most \(H\).

For any primitive \(\{0,u,v\}\) of diameter at most \(H\), a maximizing
frequency \(r\) has signed residues \(x\equiv ru\), \(y\equiv rv\)
of size \(O(H)\), by the same estimate. Then \(uy-vx\equiv0\pmod p\).
As soon as \(p>C H^2\), this entails \(uy=vx\) over the integers.
Primitivity gives \((x,y)=t(u,v)\) for an integer \(t\ne0\).
All three distances \(|tu|,|tv|,|t(v-u)|\) are \(O(H)\). On this
range each sine squared in the identity increases strictly with its
absolute argument. Hence \(|t|=1\) at the maximum and \(r=\pm1\).
If two such representatives give the same affine class, the dilation
relating them must carry the two maximizing frequencies to each other,
so it is \(\pm1\). As \(p>3H\), the gap outside each representative's
short interval is its unique longest cyclic gap. It follows that the
two integer triples agree up to translation and reflection.

The radii of different triple classes are distinct. Indeed equality at
two maximizing frequencies gives equality of the multisets of signed
differences there by the minimal polynomial \(\Phi_p\) and evaluation
at 1. For three points these multisets determine the points up to
translation and reflection. To see this, orient the increments around
one triangle; their sum is zero. Changing the signs of the increments
while keeping the sum zero forces the sum of the changed increments
to vanish. No proper nonempty subset can have sum zero. Thus the
choice of signs is unique up to simultaneous reversal. Permuting three
increments reconstructs a translate or a reflection of the same set.

\paragraph{The relevant algebraic numbers.}
Take one primitive nonprogression representative per reflection class
of diameter at most \(H\). Write \(F(X)=1+X^u+X^v\).
By the irreducibility theorem for trinomials of Ljunggren~\cite{Ljunggren},
the noncyclotomic part \(g\) of \(F\) is irreducible. A unit-circle zero
of \(F\) has powers \(X^u,X^v\) equal to the two primitive cube roots,
so primitivity forces \(X^3=1\). These zeros are simple since \(u<v\).
Therefore \(F=g\) or \(F=\Phi_3g\). In both cases \(g\) is
nonreciprocal since \(F\) is nonreciprocal. Include both \(g\) and its
reciprocal \(g^*(X)=X^{\deg g}g(1/X)\) in a list. The resulting
monic polynomials are all distinct. Equality of two of them determines
the presence of \(\Phi_3\) from their common value at 1, which is 1
or 3. It then gives equal original trinomials, up to reciprocation.

Let \(K=\mathbb Q(\zeta)\), with integers
\(\mathcal O_K=\mathbb Z[\zeta]\). Each polynomial in the list has
\[
       \log |N_{K/\mathbb Q}(g(\zeta))|
         \ \ge\ p\log\theta-O(H\log p),
\]
where \(\theta>1\) is the real root of \(X^3-X-1\).
To prove this estimate, Smyth's theorem~\cite{Smyth} gives
\(M(F)=M(g)\ge\theta\) for the Mahler measure. At every grid point
\(z=\zeta^r\), \(0\le r<p\), we have
\[
    |F(z)|\ge\bigl||1+z^u|-1\bigr|\ge c_0/p
\]
for an absolute \(c_0>0\). The function
\(\bigl|2|\cos(\pi t)|-1\bigr|\) on \([0,1]\) vanishes only at
\(1/3,2/3\), linearly at both, and the distance of a \(p\)-grid point
from these two numbers is at least \(1/(3p)\).
Truncate \(\log|F(e^{2\pi i t})|\) from below at \(\log(c_0/p)\).
The truncated function agrees with the original at all grid points,
and its integral is at least \(\log M(F)\). Its total variation is
\(O(H\log p)\), since the derivative of
\(|F(e^{2\pi i t})|^2\) is a nonzero trigonometric polynomial of
degree at most \(H\), and hence has at most \(2H\) zeros on the circle.
On each of the \(p\) intervals between consecutive grid points the
integration error for the endpoint value is at most the variation on
the interval divided by \(p\). Summing and deleting the term
\(\log F(1)=\log 3\) gives the norm estimate for \(F\).
Dividing by \(\Phi_3(\zeta)=(1-\zeta^3)/(1-\zeta)\) preserves
the absolute norm, as does reciprocation.

For any two distinct \(g,h\) on the list, their shared prime ideal
factors satisfy
\[
   N\big((g(\zeta),h(\zeta))\big)
       \le |\operatorname{Res}(g,h)| \le 3^{2H}.
\]
For the first inequality, \(\mathbb Z[X]/(g,h)\) surjects onto the
indicated quotient of \(\mathcal O_K\). The source has cardinality
\(|\operatorname{Res}(g,h)|\), the absolute determinant of multiplication
by \(h\) on the free abelian group \(\mathbb Z[X]/(g)\). For the second,
take the oriented trinomial \(F_h\) containing \(h\). Its only possible
other factor is \(\Phi_3\), so
\(|\operatorname{Res}(g,h)|\le |\operatorname{Res}(g,F_h)|\).
At a root \(\alpha\) of \(g\) we have
\(|F_h(\alpha)|\le3\max(1,|\alpha|)^H\). Multiplication over the
roots gives at most \(3^{\deg g}M(g)^H\le 3^{2H}\), using
\(M(g)=M(F)\le3\).

\paragraph{Independence and frequencies.}
For each column \(g\) form its nonnegative valuation vector
\(v_g=(\operatorname{ord}_{\mathfrak q}(g(\zeta))
\log N\mathfrak q)_{\mathfrak q}\). The sum of its entries is
at least \(p\log\theta-O(H\log p)\), while the sum of coordinatewise
minima with another column is at most \(2H\log3\). Assign every
coordinate to a column on which the entry is largest, breaking ties
arbitrarily, and retain in each column only the coordinates assigned to
it. At every discarded coordinate the entry is at most its minimum
with the entry of the winning column. There are \(O(H^2)\) columns, so
the discarded mass per column is \(O(H^3)\). For
\(H\le c_1p^{1/3}\) with a sufficiently small absolute \(c_1>0\),
each column retains strictly more mass than it loses. The retained
vectors have disjoint supports. For any nontrivial real linear
combination the norm of its retained part is thus strictly larger than
the sum of the norms of the discarded parts. The columns are linearly
independent.

In particular the elements \(g(\zeta)\) are multiplicatively
independent modulo units. For each oriented trinomial put
\(w_F=F(\zeta)/|F(\zeta)|\).
The ratio \(w_F^2=F(\zeta)/\overline{F(\zeta)}\) equals
\(g(\zeta)/g^*(\zeta)\) times a root of unity. Independence of
all the valuation columns rules out a nonzero product of the
\(w_F^p\) raised to integer powers being a root of unity.
Kronecker--Weyl now gives joint uniform distribution of their powers
\((w_F^{pm})_F\) on the full torus.

For a short triple the two maximizing frequencies are \(\pm1\).
Writing its radius as \(R\), the leading contribution to
\(p s_{1+pm}-3^{2+pm}\) is
\(2R^{2+pm}\operatorname{Re}(w_F^{pm})\).
For the progression the corresponding phase always has real part 1.
Away from an arbitrarily small neighborhood of the zeros of the
finitely many relevant cosines, exponential separation of the distinct
radii decides every comparison. In particular the target wins exactly
when its cosine is negative and all \(j-1\) larger nonprogression
cosines are positive, up to a set of indices of density zero.
Here a smaller-radius class exists for all large \(p\), since there are
at least \((p-2)/6\) affine classes of triples (normalize two ordered
points to 0 and 1), whereas there are only \(O(H^2)\) short classes.
Uniform distribution gives density \(2^{-j}\).
Finally the number of coprime pairs \(0<u<v\le D\) is
asymptotic to \(3D^2/\pi^2\); factoring out reflection and discarding
the progression leaves \(\gg D^2\) distinct classes. Taking
\(D=\lfloor c p^{1/3}\rfloor\) proves the assertion.
\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(308,100)
\put(78,21){\textcolor{blue!8}{\rule{84pt}{31pt}}}
\put(78,52){\textcolor{teal!25}{\rule{84pt}{31pt}}}
\put(162,21){\textcolor{orange!27}{\rule{84pt}{62pt}}}
\put(78,21){\framebox(168,62){}}
\put(162,21){\line(0,1){62}}
\put(78,52){\line(1,0){84}}
\put(4,65){\makebox(68,8)[r]{\small $\cos\theta_2<0$}}
\put(4,34){\makebox(68,8)[r]{\small $\cos\theta_2>0$}}
\put(78,6){\makebox(84,8){\small $\cos\theta_1>0$}}
\put(162,6){\makebox(84,8){\small $\cos\theta_1<0$}}
\put(78,64){\makebox(84,8){Class 2}}
\put(78,33){\makebox(84,8){\small Later classes}}
\put(162,48){\makebox(84,8){Class 1}}
\end{picture}
\caption{The first two leading phases, for triples with at least three nonprogression classes and independent phases at the first two ranks. Each angle ranges from \(-\pi/2\) to \(3\pi/2\). The first class wins on half the torus, the second on a quarter. The remaining quarter goes to lower-radius classes.}
\end{figure}

\paragraph{A concrete prime.}
For \(p=19\), the four affine classes have representatives \(\{0,1,t\}\) with
\(t=2,3,4,8\). Up to the common normalization in the Fourier formula,
their largest moduli are approximately \(2.892,2.750,2.545,2.347\),
respectively. The last class attains its maximum at frequency \(3\);
using frequency \(1\) for every displayed representative would give the wrong modulus.
The progression (\(t=2\)) never wins. The rank certificate in
Section~\ref{sec:triple-rank-certificate} gives exact winning densities
\(1/2,1/4,1/4\) for \(t=3,4,8\). The class with \(t=8\) wins the entire
quarter on which the two larger nonprogression classes have positive leading cosines.

\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrrrrr@{}}
\toprule
\(m=(k-1)/19\)&1&2&3&4&5&6&7&8&9&10&11&12\\
Winning \(t\)&3&3&8&3&3&4&4&3&4&8&3&4\\
\bottomrule
\end{tabular}
\end{center}
These twelve outcomes come from integer convolution. Starting with one unit of mass at residue zero, replace \(v(j)\) by \(v(j)+v(j-1)+v(j-t)\) at every step, taking residues modulo 19. After \(k\) steps the sum of the entries at \(0,1,t\) is exactly the desired count. The script \texttt{Example\_19.py} reproduces the table. The limiting frequencies follow from phase independence, separately from this finite sample.

\paragraph{Ranking a fixed integer triple.}
Write a primitive nonprogression in the form \(\{0,u,u+v\}\) with \(0<u<v\) and \(\gcd(u,v)=1\), using reflection to put the shorter gap first. Define
\[
       Q=u^2+uv+v^2,\qquad H=u^2v^2(u+v)^2.
\]
Order these pairs lexicographically by increasing \((Q,H)\).
For fixed triples and sufficiently large \(p\), writing
\(t=2\pi/p\) gives
\[
 \rho_B^2=9-2Qt^2+\tfrac16 Q^2t^4
                -\tfrac1{360}(2Q^3+3H)t^6+O_B(t^8).
\]
The elementary symmetric functions of \(u^2,v^2,(u+v)^2\) are
\(2Q,Q^2,H\), so distinct canonical triples have distinct pairs
\((Q,H)\). In conjunction with localization this shows that, for each
fixed target, all triples of greater radius, for large \(p\), are
precisely the progression and the pairs earlier in our list.

If the fixed triple has position \(j\) in this list, its density for each sufficiently large prime is therefore exactly \(2^{-j}\). The first \(J\) fixed shapes together account for density \(1-2^{-J}\) at every sufficiently large prime, with the prime threshold depending on \(J\).

\section{Almost every triple class at almost every prime}
\label{sec:density-one}

Let \(E(p)\) count the nonprogression affine classes of triples in
\(\mathbb F_p\) that win uniquely for only finitely many exponents
\(k=1+pm\) with \(m\) a positive integer. Then
\[
                 \sum_{\substack{X\le p\le2X\\ p\ \mathrm{prime}}} E(p)
                          = O(X^{3/2}).
\]
Consequently all but \(O(\sqrt p\,(\log p)^2)\) classes recur for all
primes outside a set of relative density zero. Since there are at least
\((p-2)/6\) affine classes, the proportion of recurring classes among all
pairs consisting of a prime and a class tends to one.

\paragraph{A fixed collection for a whole interval of primes.}
Normalize any triple to \(\{0,1,t\}\). Partition the square \([0,p)^2\)
into \(\lfloor\sqrt{p-1}\rfloor^2<p\) equal boxes. Two of the \(p\)
points \((r,rt\bmod p)\) lie in the same box. Subtracting them gives a
nonzero frequency at which the centered representatives of both residues
have absolute value \(O(\sqrt p)\). The squared modulus there is at least
\(9-O(1/p)\). At a maximizing frequency the sine estimate in
Section~\ref{sec:uniform-triples} now bounds each centered difference
by \(O(\sqrt p)\). Thus a maximizing image lifts to an integer triple of
width \(O(\sqrt p)\). Its normalized differences are primitive:
otherwise dividing by their common divisor would shorten all three
differences, strictly increasing the modulus once this width is less
than \(p/2\).

Take \(H=C\lceil\sqrt X\rceil\) for a sufficiently large absolute
constant \(C\). The collection \(\mathcal G\) of the nonreciprocal
irreducible factors of these primitive integer trinomials of width at
most \(H\), including their reciprocals, suffices simultaneously for
every prime in \([X,2X]\). Discard the progression, and identify equal
polynomials. The argument in Section~\ref{sec:uniform-triples} gives
\(O(H^2)\) distinct pairwise coprime factors. Its norm estimate, uniform
at this width, gives
\(\log |N_{\mathbb Q(\zeta_p)/\mathbb Q}g(\zeta_p)|\ge c p\)
for every \(g\in\mathcal G\) and all sufficiently large \(X\), since
the error \(O(H\log p)\) is \(o(p)\).

A consequence at a single prime is worth recording. For an absolute \(c>0\), any chosen list of at most \(c\sqrt p\) distinct nonprogression triple classes has independent phases at their maximizing frequencies. Indeed the list requires only \(O(c\sqrt p)\) oriented factors of width \(O(\sqrt p)\). The overlap bound from Section~\ref{sec:uniform-triples} costs \(O(c p)\) in each column, while its norm has logarithm at least a positive constant times \(p\). The same disjoint-support argument applies for small \(c\). This estimate concerns maxima, where the rectified representatives are short.

\paragraph{Sharing a resultant across primes.}
For distinct \(g,h\in\mathcal G\), write \(d_p(g,h)\) for the
absolute ideal norm of \((g(\zeta_p),h(\zeta_p))\). For any finite
set of primes,
\[
                  \prod_p d_p(g,h)\le |\operatorname{Res}(g,h)|
                                      \le 3^{2H}.
\]
The finite ring \(\mathbb Z[X]/(g,h)\) has cardinality
\(|\operatorname{Res}(g,h)|\), and quotienting further by \(\Phi_p\)
gives a ring of cardinality \(d_p(g,h)\). For distinct primes \(p,q\),
the product of \(\Phi_q(\zeta_p^j)\) for \(1\le j<p\) equals 1,
because multiplication by \(q\) permutes the nonzero residues modulo
\(p\) and \(\Phi_q(z)=(z^q-1)/(z-1)\). Thus \(\Phi_p,\Phi_q\) have
unit resultant (a prime-index case of the classical cyclotomic resultant formula~\cite{Apostol}) and are comaximal over \(\mathbb Z\). The Chinese
remainder theorem proves the product inequality. The upper bound is
that of Section~\ref{sec:uniform-triples}.

Call \(g\) exceptional at \(p\) if
\(\sum_{h\ne g}\log d_p(g,h)\ge \log |N g(\zeta_p)|\), and let
\(b_p\) count exceptional factors. Nonexceptional factors at \(p\)
have values multiplicatively independent modulo units. Indeed, given
a relation among their valuations, choose a participating \(g\) with
largest absolute coefficient. Writing \(v_h\) for valuations at a fixed
prime ideal, the relation forces \(v_g\le\sum_{h\ne g} v_h\) and thus
\(v_g\le\sum_{h\ne g}\min(v_g,v_h)\). Sum over prime ideals with
weights equal to their logarithmic norms to contradict
nonexceptionality. Hence the rank of the phases of all \(q_p\)
nonprogression classes modulo torsion is at least \(q_p-b_p\):
distinct modular classes give disjoint reciprocal-factor pairs in
\(\mathcal G\), and the phases of all the classes for which both
factors are nonexceptional are independent. The product bound gives
\[
     \sum_{X\le p\le2X} b_p \le \frac{1}{c X}
             \sum_{g\ne h}\log|\operatorname{Res}(g,h)|
                    = O(H^5/X)=O(X^{3/2}).
\]

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(346,79)
\put(32,48){\makebox(280,21){\(R=\mathbb Z[X]/(g,h),\qquad |R|=|\operatorname{Res}(g,h)|\)}}
\put(162,27){\makebox(18,21){\Large$\downarrow$}}
\put(182,31){\small surjective by the Chinese remainder theorem}
\put(0,4){\makebox(346,21){\(R/(\Phi_{p_1})\ \times\ R/(\Phi_{p_2})\ \times\cdots\times\ R/(\Phi_{p_t})\)}}
\end{picture}
\caption{One pair of polynomials, many different primes. The size of the quotient for prime \(p_i\) is the norm of the common ideal divisor at \(\zeta_{p_i}\). Surjectivity bounds the \emph{product} of these sizes by the fixed resultant. Taking logarithms gives the sum estimate used above.}
\end{figure}

\paragraph{From rank to winning classes.}
For completeness, equality of two squared Fourier moduli implies equality
of the multisets of directed pair differences in the corresponding
frequency images: the difference of their difference polynomials is
divisible by \(\Phi_p\), has degree at most \(p-1\), and vanishes at
1, so it is zero. Such a multiset determines a triple up to translation
and reflection. Indeed, the three directed differences around a
triangle are nonzero and sum to zero, and no nonempty proper sublist
sums to zero. After choosing one element from each opposite pair,
another valid choice of signs can only change all signs, since the
sum of the sign-changed sublist would otherwise be zero in odd
characteristic. Reordering a cyclic list of three differences gives a
translated or reflected triple. This argument also handles repeated
differences. It proves both that distinct affine classes have distinct
radii and that all maximizing images within one class agree up to a
translation or reflection. Thus the combined leading term for any
class is a positive multiplicity times the real part of a single
unit phase power, at that class's radius.

Scan the nonprogression classes in decreasing order of their radii. Whenever a new phase increases the rank modulo
torsion, it can have negative real part simultaneously with all the
preceding phases having positive real part. To see this, choose a
maximal independent subset of the preceding phases. Positive powers
of every remaining preceding phase are monomials in those chosen, up
to roots of unity. By raising all phases to a fixed common power and
applying Kronecker--Weyl to the independent phases together with the
new one, one can approach the identity in the preceding coordinates
and simultaneously approach \(-1\) in the new coordinate. More
explicitly, choose an integer \(M\) clearing the denominators in every
relation that expresses a preceding phase in terms of the chosen
phases, including their torsion orders. Along \(m=Mn\), all preceding
phases are monomials in powers of the chosen phases at \(n\); the
new phase at \(Mn\) is independent of these. This gives a nonempty
relatively open region of positive natural density. The leading-term
comparison there makes the new class the unique minimizer. This uses
the elementary fact that all maximizing frequency images of a triple
are translates or reflections of each other, so their leading real
phases agree, even if the maximum has several conjugate pairs.

There are at least \(q_p-b_p\) rank increases. It follows that
\(E(p)\le b_p\), proving the sum bound. Finally at most
\(O(X/(\log X)^2)\) primes of \([X,2X]\) can have
\(E(p)>\sqrt X(\log X)^2\). By the prime number theorem this is
a proportion \(O(1/\log X)\) of the primes in that interval. Summing
dyadically proves the asserted relative-density statement.

\section{Four-element shapes}\label{sec:four-shapes}
A set of integers is \emph{centrally symmetric} if it is invariant under
some reflection \(x\mapsto b-x\). Translate a four-set to minimum zero
and divide its elements by their greatest common divisor to get a primitive
representative. Its diameter is the largest element of this representative.
Recall that the admissible exponents have the form \(k=1+mp\).

\begin{theorem}\label{thm:short-four}
There is an absolute constant \(c>0\) such that the following holds for
every sufficiently large prime \(p\) and every primitive integer four-set
\(A\) of diameter at most \(c p^{1/4}\), viewed in \(\mathbb F_p\).
The arithmetic progression is the unique minimizing affine class with
density \(1/2\) among positive integers \(m\). Every other centrally
symmetric shape minimizes for only finitely many \(m\). Every asymmetric
shape is the unique minimizing affine class with positive density.
More precisely, let \(j\) be one plus the number of asymmetric affine
classes whose largest nontrivial Fourier modulus exceeds that of \(A\).
For asymmetric \(A\) the density is \(2^{-j-1}\). In particular at least
\(c' p^{3/4}\) distinct four-point classes uniquely minimize infinitely often,
for an absolute \(c'>0\).
\end{theorem}

\begin{proof}
We give the details where the extra point affects the argument for triples.

\emph{The phase determines the shape.}
Write \(P_A(X)=\sum_{a\in A}X^a\), and
\(P_A^*(X)=X^{\deg P_A}P_A(1/X)\).
By Mills's corrected quadrinomial theorem
\cite[Theorem~2]{Mills}, the noncyclotomic part of an asymmetric
\(P_A\) is an irreducible, nonreciprocal polynomial \(f_A\). All four
exceptions in that theorem have constant coefficient \(-1\).
A product of cyclotomic factors would be reciprocal, which would
make \(A\) symmetric. Mills's identification of the cyclotomic part
with \(\gcd(P_A,P_A^*)\) also rules out a reciprocal \(f_A\).

We claim that \(f_A\) and \(f_B\) can agree up to reciprocation only
if \(A,B\) are translates or reflected translates. Reflect \(B\) if
necessary so that the factors agree up to a constant multiple. Cancelling
the reciprocal cyclotomic factors gives
\(P_A/P_A^*=P_B/P_B^*\); equality at \(X=1\) fixes the sign.
Here is an elementary recovery from the rational function \(R=P_A/P_A^*\). Orient the three gaps as \(u,w,v\), with \(u<v\). Direct subtraction yields
\[
 R-1=\frac{(x^u-x^v)(1+x^w)}
              {1+x^v+x^{v+w}+x^{u+v+w}}.
\]
The first nonzero coefficient determines \(u\) and fixes the orientation (reflecting negates this coefficient). Also \(R'(1)=(u-v)/2\), which determines \(v\). After dividing by \(x^u-x^v\), the result is the nonconstant fractional linear function
\[
 \frac{1+X}{1+x^v+(x^v+x^{u+v})X},\qquad X=x^w .
\]
It is injective as a function of \(X\) over \(\mathbb Q(x)\), so it determines \(w\). This proves the claim.

\emph{Uniform independence of the leading phases.}
Let \(D\) be the diameter of the target shape. The rectification argument
for triples applies to any fixed cardinality: the identity
\[
 16-\Big|\sum_{a\in A}e^{2\pi i ra/p}\Big|^2
   =4\sum_{a<b}\sin^2\!\bigl(\pi r(a-b)/p\bigr)
\]
puts every class of at least the target radius into an interval of length
\(L=O(D)\) after an affine change of variables. Indeed the right side
is \(O(D^2/p^2)\) at frequency one for the target. Subtract one point,
take least absolute residues and divide out their greatest common divisor.
For a primitive representative \(\{0,a,b,d\}\) in \([0,L]\), every
maximizing frequency \(r\) has signed residues
\(x_a,x_b,x_d\) of \(ra,rb,rd\) of size \(O(L)\).
All minors of the matrix with rows \((a,b,d)\) and
\((x_a,x_b,x_d)\) are multiples of \(p\) of size \(O(L^2)\), hence zero.
The second row is an integer multiple of the first by primitivity;
strict monotonicity of \(\sin^2 t\) on \([0,\pi/2]\) shows that only
the multiples \(\pm1\) maximize. The same minor argument shows that
distinct bounded primitive shapes remain affinely inequivalent up to
reflection.

Here is the lower bound needed for the norm argument. With
\(\zeta=e^{2\pi i/p}\), the imaginary part of
\(e^{-\pi i ra/p}P_A(\zeta^r)\) equals
\[
 2\cos\!\bigl(\pi r(b-d)/p\bigr)
   \sin\!\bigl(\pi r(b+d-a)/p\bigr).
\]
For \(1\le r<p\), the cosine has absolute value at least
\(\sin(\pi/(2p))\) because \(p\) is odd. The sine has absolute value
at least \(\sin(\pi/p)\), since \(b+d-a\) is nonzero and smaller than
\(p\) for \(0<a<b<d\le L\). Thus the sampled logarithms are bounded
below by \(-2\log p-O(1)\). Truncating \(\log|P_A(e^{it})|\) there gives
total variation \(O(L\log p)\): its monotonicity intervals are cut out by
the derivative of a trigonometric polynomial of degree at most \(L\).
The equally spaced Riemann sum is therefore at least
\(p\log M(P_A)-O(L\log p)\), where \(M\) denotes Mahler measure.
At a cyclotomic zero of \(P_A\), its four unit summands pair into opposites
(for four unit vectors adding to zero, the two chords determined by the
first pair and the negatives of the second have the same midpoint).
Thus every cyclotomic order divides twice a positive difference of
points of \(A\), and is between \(2\) and \(2L\). Its cyclotomic polynomial
evaluated at \(\zeta\) is a unit, since its norm is the resultant with
\(\Phi_p\), equal to \(1\) for \(1<d<p\).
The Mahler measure bound for nonreciprocal algebraic integers used above
now yields \(\log |N(f_A(\zeta))|\gg p\) uniformly; the same holds
for \(f_A^*\).

There are \(O(L^3)\) asymmetric primitive shapes to consider. Apply the
valuation argument for triples to their distinct irreducibles and
reciprocals. For clarity, each pair has log ideal-gcd norm \(O(L)\).
The quotient by the ideal gcd is a quotient of
\(\mathbb Z[X]/(f,g)\), of order \(|\operatorname{Res}(f,g)|\);
this resultant divides \(\operatorname{Res}(f,P_B)\) for the corresponding
quadrinomial or its reciprocal and the latter has absolute value at most
\(4^{\deg f}M(f)^L\) by evaluating at the roots of \(f\). Here also
\(M(f)\le4\). For a factor and its own reciprocal use the reflected
quadrinomial. The total overlap cost per vector is \(O(L^4)\), below
half of its norm when \(D\le c p^{1/4}\) and \(c\) is small.
Assigning each prime ideal to a vector of maximum valuation therefore
proves linear independence, exactly as in the triple argument.
The phase ratios of the asymmetric shapes are consequently
multiplicatively independent modulo roots of unity.

There are no ties in radius among these distinct short shapes. Equality
of the squared moduli at \(\zeta\) forces equality of the two Laurent
polynomials \(P_A(X)P_A(1/X)\), \(P_B(X)P_B(1/X)\), since their
difference becomes a polynomial of degree at most \(2L<p-1\).
The multiset of six positive distances of four collinear points determines
the set up to translation and reflection. Indeed write the consecutive
gaps as \(u,v,w\) with \(u\le w\), and put \(d=u+v+w\). The two largest
distances are \(d\) and \(d-u\), determining \(u\). Delete one copy
of each of \(d,d-u,u\). The remaining multiset is \(\{v,w,u+v\}\),
whose sum gives \(d+v\).

\emph{Parity and frequency.}
For odd \(m\), the integer \(k\) is even and so is the set size.
Theorem~5(1) of Chervak, Pikhurko and Staden \cite{CPS} makes the progression
the unique minimizing class for all sufficiently large such \(m\).
For even \(m\), symmetry makes every centered Fourier term nonnegative:
if a set is symmetric about \(c\in\mathbb F_p\), its \(r\)th coefficient
equals \(\zeta^{rc}\) times a real number (using the positive-exponent Fourier
convention), and \(mp\) is even. A symmetric target consequently has
correction at least \(R^{2+mp}\) at radius \(R\) and loses eventually to
any single class of strictly smaller radius. Such a class exists: the
\(O(L^3)\) rectified classes are fewer than
\(\binom p4/(p(p-1))\). Thus the progression wins with density exactly
\(1/2\), and the other symmetric bounded classes occur only finitely often.

For an asymmetric target, take the even subsequence \(m=2n\).
Kronecker--Weyl equidistribution of the independent phases on this
subsequence gives independent fair signs for their cosines in the limiting
distribution. Off arbitrarily small neighborhoods of the cosine zeros,
the target uniquely wins exactly when all \(j-1\) larger asymmetric
classes have positive leading cosine and its own leading cosine is negative.
Every symmetric challenger has positive correction, the other asymmetric
classes have exponentially smaller corrections, and the existence of
a strictly smaller class rules out winning with positive leading cosine.
The neighborhoods have vanishing limiting measure as their widths decrease.
The conditional density is \(2^{-j}\), giving \(2^{-j-1}\) overall.

Finally, there are \(\Omega(D^3)\) bounded primitive asymmetric shapes.
Among choices of three distinct positive coordinates at most
\(\sum_{q\ge2}\binom{\lfloor D/q\rfloor}{3}
 \le(D^3/6)\sum_{q\ge2} q^{-3}\) have a common divisor greater than one;
the sum of reciprocal cubes from \(2\) onward is less than one.
Symmetric shapes account for \(O(D^2)\) choices and reflection costs a factor
of at most two. Taking \(D=\lfloor c p^{1/4}\rfloor\) gives the claimed count.
\end{proof}

\section{An arithmetic classification for a fixed integer shape}
\label{sec:fixed-general}

The construction in Section~\ref{sec:shorttriples} has a version for a
fixed integer set of any cardinality. It gives a polynomial-factorization
test whose answer, including the exact winning frequency, is the same
for all sufficiently large primes. This matters when different shapes
share a nonreciprocal factor. Factoring the autocorrelation and interchanging reciprocal factors is classical in the theory of homometric sets (Rosenblatt and Seymour~\cite{RS}). Here the signed multiplicity differences in a factor pair describe the angles that control minimization.

\begin{theorem}\label{thm:fixed-general}
Let \(a\ge3\), and let \(A\subset\mathbb Z\) have \(a\) elements. For
all sufficiently large primes \(p\) the natural density, in \(m\), of
the exponents \(1+pm\) at which \(A\bmod p\) is the unique minimizing
affine class is a constant depending only on \(A\). The construction
below determines whether this constant is positive by factoring a
finite list of integer polynomials and testing real polynomial
inequalities. A zero answer means the class occurs only finitely often
for each such \(p\).
\end{theorem}

\paragraph{Which masks enter the test?}
Translate each shape to have minimum zero, divide out the common divisor
of its differences and identify reflections. Write
\(P_B(x)=\sum_{b\in B}x^b\) for its \emph{mask} and
\(d_B=\max B\). For fixed \(a\) a target of diameter \(D\) has
\(a^2-|P_A(e^{2\pi i/p})|^2=O_a(D^2/p^2)\).
The identity giving this loss as a sum of squared sines in
Section~\ref{sec:shorttriples} holds with all \(\binom a2\) differences.
The same argument therefore gives a finite pool of primitive shapes
of diameter \(O_a(D)\) containing every competitor of at least the
target radius. An explicit cutoff is \(2\lceil \pi\sqrt{\binom a2}D\rceil\):
the centered absolute difference at any qualifying frequency is at most
\(\tfrac{\pi}{2}\sqrt{\binom a2}D\), by comparing the upper and lower
sine bounds. For primitive shapes in this pool, the only maximizing
frequencies are \(\pm1\) if \(p>C_aD^2\). Indeed, if \(y_i\) is the
bounded centered lift of \(rb_i\) then all determinants
\(b_i y_j-b_j y_i\) are \(O_a(D^2)\) and divisible by \(p\), hence
zero. The vectors \((y_i)\) and \((b_i)\) are thus proportional by a
nonzero integer, and the sine comparison used above forces it to be
\(\pm1\). This also shows two primitive representatives in this pool are
affinely equivalent only when they agree up to translation or reflection:
an affine equivalence takes a maximizing frequency to one of the two
maximizing frequencies of the other representative, so its multiplier
is \(\pm1\); the gap outside the short supporting interval fixes the
translation.

Order the pool by the germs at \(t=0^+\) of
\(L_B(t)=|P_B(e^{it})|^2\), largest first, and retain the target,
the larger shapes, and other shapes tied with the target. This order
agrees with the order of their radii for all large primes. The ordering
is effective by the Taylor series of the finite cosine sums. Ties are
exact identities of Laurent polynomials
\(P_B(x)P_B(x^{-1})=P_C(x)P_C(x^{-1})\); these also give \(d_B=d_C\).
There is at least one smaller-radius competitor for large \(p\):
choose a fixed primitive \(a\)-set with a larger sum of squared
differences than the target (for instance, move the last point of
\(\{0,1,\ldots,a-1\}\) sufficiently far to the right).
The quadratic Taylor coefficient and the maximum-frequency argument
give the strict inequality.

\paragraph{Factorization and the test.}
Factor the retained masks over \(\mathbb Q\) into monic irreducibles,
each with constant term \(\pm1\). In each nonreciprocal pair choose
one member \(F\), the other being
\(F^\vee(x)=F(0)^{-1}x^{\deg F}F(x^{-1})\).
Let \(v_B(F)\) be the multiplicity of \(F\) in \(P_B\) minus that
of \(F^\vee\). Give each pair a unit-circle variable \(Z_F\); the
full product of circles has normalized Haar probability \(\lambda\).
For \(\epsilon=0,1\) define
\[
  h_B^\epsilon(Z)=(-1)^{\epsilon d_B}
           \operatorname{Re}\prod_F Z_F^{v_B(F)}.
\]
Let \(V_A^\epsilon\) be the open set where \(h_A^\epsilon<0\), all
higher-radius shapes have \(h_B^\epsilon>0\), and all other
equal-radius shapes have \(h_B^\epsilon>h_A^\epsilon\). Then the
constant in Theorem~\ref{thm:fixed-general} is
\[
            \tfrac12\big(\lambda(V_A^0)+\lambda(V_A^1)\big).
\]
In particular the criterion is nonemptiness of either open set.

\begin{proof}
For a factor \(F\), near \(t=0\) put
\[
 \theta_F(t)=\arg(F(e^{it})/F(1))-(\deg F)t/2,
 \qquad \theta_F(0)=0 .
\]
The branch exists because \(P_B(1)=a\ne0\).
Reciprocity gives \(\theta_{F^\vee}=-\theta_F\);
reciprocal factors have phase zero. With \(t=2\pi/p\), the real
part of the leading phase for \(B\) at \(m\equiv\epsilon\pmod2\)
equals \(h_B^\epsilon(Z)\) at \(Z_F=e^{imp\theta_F(t)}\).

These coordinates are jointly equidistributed on the full torus within
each parity for all sufficiently large primes. To see this, all oriented factors \(F,F^\vee\) in the finite list are pairwise coprime. A nonreciprocal irreducible has no root on the unit circle, since complex conjugation would then give it a common root with its reciprocal. Its Mahler measure exceeds one. In particular
\[
 |N(F(\zeta_p))|=\prod_{F(\alpha)=0}
    \left|\frac{\alpha^p-1}{\alpha-1}\right|\longrightarrow\infty .
\]
A prime ideal dividing two different factor values lies over a rational prime \(\ell\) dividing their fixed nonzero resultant. For \(p\ne\ell\), the reduction of \(\zeta_p\) has order \(p\), because \(\Phi_p(1)=p\). Its degree over \(\mathbb F_\ell\) is at most the degree of either monic factor. Thus \(p\mid \ell^e-1\) for some bounded \(e\), excluding all sufficiently large \(p\). For these primes every oriented factor has a prime ideal divisor private to it. Its valuation in
\(e^{2ip\theta_F(t)}=(F(\zeta)/(F(0)F^\vee(\zeta)))^p\) is nonzero,
and in the other coordinates it is zero. Valuations exclude all
multiplicative relations. Kronecker--Weyl gives the claimed
equidistribution on both parity classes.

If two different canonical shapes tie in radius, their vectors
\(v_B,v_C\) are distinct even up to an overall sign. Indeed the equality
of autocorrelations fixes the total multiplicity in each reciprocal
pair and the multiplicity of each reciprocal factor. The differences
\(v_B\) recover the mask, and their negatives recover its reflection.
Thus the equal-radius comparisons are nonzero trigonometric polynomials;
each individual cosine, including a constant sign, also has zero set
of measure zero. For comparisons of different radii, the greater
radius supplies both leading frequencies. For equal radii the two
leading cosines are subtracted with the same positive coefficient.
The sign-stabilization argument of Section~\ref{sec:torus} shows that
these leading comparisons determine the winner for all sufficiently
large exponents at each fixed prime. All lower-radius classes test
the same negative sign of \(h_A^\epsilon\), and at least one such
class exists. Taking Haar measure of the winning regions on the two
parities proves the formula and the finiteness assertion.
\end{proof}

\paragraph{An asymmetric five-point shape that eventually never wins.}
Let \(C=\{0,1,2,3,5\}\) and \(A=\{0,1,5,6,9\}\). Then
\[
              P_A=(x^4-x^2+1)P_C .
\]
The extra factor is reciprocal, and the two diameters are both odd.
Consequently \(h_A^\epsilon=h_C^\epsilon\) for both parities.
The sums of squared differences are \(274\) for \(A\) and \(74\) for
\(C\), so \(C\) has strictly greater radius for all large \(p\).
Thus each \(V_A^\epsilon\) is empty: this asymmetric shape is a
minimizer for only finitely many \(m\) at every sufficiently large
prime.

\paragraph{Deciding a single occurrence for a short target.}
For fixed \(a\) and \(p>C_aD^2\), the at-least-once problem for a
target of primitive diameter \(D\) is effective even when \(a>5\).
Enumerate all classes and compare exact algebraic radii at that prime.
The high-radius classes and target have just the two maximizing
frequencies proved above. Each comparison with a lower class therefore
has a single leading cosine; each same-radius comparison has the
difference of two cosines. For the latter use
\(\cos x-\cos y=-2\sin((x+y)/2)\sin((x-y)/2)\).
The algebraic phase ratios (and products) of two inequivalent
classes of the same radius are nontorsion by the cyclotomic argument
of Section~\ref{sec:torus}, also applied after conjugating one phase.
Baker--W\"ustholz therefore gives an effective lower bound
\(c m^{-C}\) for the magnitude of their leading difference.
A torsion phase in a single cosine has real part \(\pm1\) along
the orbit, as in Section~\ref{sec:finite}. In all cases the
remaining contribution, after normalization, is exponentially small
with computable constants. This gives a computable cutoff for all
comparisons involving the target; exact convolution below it and the
recurrence criterion of Section~\ref{sec:torus} decide whether the
target ever occurs.

\section{A uniform range for the factorization test}\label{sec:uniform-general}

Fix \(a\ge5\). There is a constant \(c_a>0\) such that the factorization
and Haar-measure test of Section~\ref{sec:fixed-general} applies to
\emph{every} primitive \(a\)-set of diameter \(D\le c_a p^{1/a}\)
for all sufficiently large primes \(p\). In this uniform statement order
the pool by its actual squared radii \(|P_B(e^{2\pi i/p})|^2\).
Keep the same characters \(h_B^\epsilon\) and strict inequalities.
This gives a description using the integer factorizations of bounded
masks even when their diameters grow with \(p\).

\begin{proof}
Rectification puts all competitors of at least the target radius into
the pool of diameter \(H=O_a(D)\). Their only maximizing frequencies
are \(\pm1\), since \(p\gg_a H^2\). There are \(O_a(H^{a-1})\) masks in
the pool, fewer than \(\binom pa/(p(p-1))\) for all sufficiently large
\(p\), so a strictly smaller-radius competitor exists. Each mask has
at most \(O_a(1)\) nonreciprocal irreducible factors counted with
multiplicity, because its Mahler measure is at most \(a\), whereas
each such factor has measure at least Smyth's constant
\(\theta>1\)~\cite{Smyth}. Form the list of all \emph{distinct} monic
nonreciprocal factors and their monic reciprocals, including reflected
masks as hosts.

Here are uniform lower bounds for their valuation masses. A factor
\(g\) of degree \(d\le H\) has coefficient heights at most
\(2^d M(g)\le a 2^H\), by the elementary symmetric functions of its
roots. Since \(g\) and its reciprocal \(g^\vee\) are distinct
irreducibles, their resultant is a nonzero integer. The adjugate of
the Sylvester matrix gives integer polynomials \(U,V\) of degrees
less than \(d\) with
\(Ug+Vg^\vee=\operatorname{Res}(g,g^\vee)\), up to sign. Every coefficient
of \(U,V\) is a minor bounded in absolute value by
\((\sqrt{2H}\,a2^H)^{2H}=\exp(O_a(H^2))\) by Hadamard's inequality.
On the unit circle \(|g^\vee(z)|=|g(z)|\), giving
\(-O_a(H^2)\le\log|g(z)|\le O_a(H)\).
The trigonometric polynomial \(|g(e^{it})|^2\) has at most \(2H\)
critical points per period, so its logarithm has variation \(O_a(H^3)\).
The grid quadrature estimate of Section~\ref{sec:uniform-triples}
therefore yields
\[
  \log|N_{\mathbb Q(\zeta)/\mathbb Q}(g(\zeta))|
     \ge p\log\theta-O_a(H^3).
\]
Here \(g(1)\ne0\); removing its contribution costs at most \(O_a(H)\).

Fix a column \(g\). For any other column \(h\), the log norm of their
ideal gcd is at most \(\log|\operatorname{Res}(g,h)|\). If \(h\) occurs in
a mask \(P\) not divisible by \(g\), then
\[
   |\operatorname{Res}(g,h)|\le|\operatorname{Res}(g,P)|
        \le a^{\deg g}M(g)^H\le a^{2H}.
\]
There are \(O_a(H^{a-2})\) exceptional columns: choose a root
\(\alpha\) of \(g\). It is nontorsion. For a mask divisible by \(g\), the
first \(a-2\) positive exponents determine the required value of the
remaining power of \(\alpha\), hence its exponent uniquely.
There are \(O_a(H^{a-2})\) such masks and each contributes only
\(O_a(1)\) columns. For these exceptions the product over root pairs
gives \(|\operatorname{Res}(g,h)|\le
2^{H^2}M(g)^H M(h)^H\), using
\(|x-y|\le2\max(1,|x|)\max(1,|y|)\).
Thus the total overlap in any column is \(O_a(H^a)\). Choosing
\(c_a\) small makes the overlap less than half its mass. Assigning
each prime ideal to a largest entry, as in Section~\ref{sec:uniform-triples},
proves independence of the valuation columns.

The centered phases for reciprocal pairs are consequently jointly
uniform on each parity of \(m\). The phase calculation in
Section~\ref{sec:fixed-general} uses the branch from \(0\) to \(2\pi/p\);
it is valid uniformly here since every mask has positive real part
on this arc for \(p>4H\). A tie of the actual radii gives an identity of
the Laurent autocorrelations, as their difference after multiplication
by \(X^H\) has degree at most \(2H<p-1\) and vanishes at \(\zeta\).
The same strict-sign and boundary argument now proves the claimed test.
\end{proof}

\section{An explicit rule for fixed five-sets}\label{sec:five-signs}

For five points the factor test takes the following simple form. It
requires only polynomial factorization, comparison of Taylor coefficients
and a consistency check on signs. All inputs to the rule are independent
of the prime once the integer target shape has been chosen.

Normalize an integer five-set \(A\) by translation and primitive dilation.
Form the finite list of normalized competitors of at least its eventual
radius as in the fixed-shape theorem, retaining one representative up
to reflection. To compare radii one can compare the germs at \(t=0^+\)
of \(P_B(e^{it})P_B(e^{-it})\), with
\(P_B(X)=\sum_{b\in B}X^b\). There are no ties between distinct shapes.
Indeed equality of the germs gives the same multiset of integer pair
distances. Equivalently, reducing modulo a sufficiently large prime gives
five-sets with the same multiset of cyclic distances. The classification of
Erickson and Jones~\cite{EJ} gives no inequivalent homometric five-sets
of sufficiently large prime order. A translation or reflection identifying
two fixed bounded configurations modulo arbitrarily large primes identifies
them over the integers as well.

For every asymmetric \(B\) on the list, delete the irreducible reciprocal
factors of \(P_B\) over \(\mathbb Q\). By Theorem~1 of Filaseta and Solan
\cite{FS}, precisely one nonreciprocal irreducible factor remains, with
multiplicity one. (A product of reciprocal factors gives a symmetric set.)
Group the asymmetric shapes by this irreducible factor up to reciprocation.
Write \(g(B)\) for the group and \(d_B=\max B-\min B\).

\begin{theorem}\label{thm:five-signs}
Every fixed symmetric integer five-set minimizes at most finitely often
for each sufficiently large prime. For a fixed asymmetric five-set \(A\),
compute its limiting frequency of unique minimization for sufficiently
large primes as follows. For each parity \(\eta\in\{0,1\}\) introduce a sign
\(s_g\in\{-1,1\}\) for each group present among the asymmetric shapes of
radius at least that of \(A\). Impose the equations
\[
 s_{g(B)}=(-1)^{\eta d_B}
       \quad\text{for each asymmetric }B\text{ of larger radius},\qquad
 s_{g(A)}=-(-1)^{\eta d_A}.
\]
Let \(h\) be the number of signs present. Put \(q_\eta=2^{-h}\) if these
equations are consistent and \(q_\eta=0\) otherwise. The natural density
of winning exponents \(m\), where \(k=1+mp\), is exactly
\(\tfrac12(q_0+q_1)\). The shape minimizes infinitely often if and only
if at least one of the two systems is consistent.
\end{theorem}

\begin{proof}
For a representative irreducible \(f\) of a group, set
\[
 \psi_f(t)=\arg\bigl(f(e^{it})/f(1)\bigr)-\tfrac12(\deg f)t,
\]
choosing the branch zero at \(t=0\). Replacing \(f\) by its reciprocal changes
\(\psi_f\) to \(-\psi_f\); a reciprocal factor has centered argument zero
near the origin. Thus for each fixed shape in this group the argument
of \(P_B(e^{it})\) is \(d_Bt/2\pm\psi_f(t)\) near the origin. At
\(t=2\pi/p\) the cosine of \(mp\) times that argument is
\[
            (-1)^{m d_B}\cos\bigl(mp\psi_f(2\pi/p)\bigr).
\]
For a symmetric five-set \(d_B\) is even, since the middle point is the
center of reflection. Its leading correction is therefore always positive.
If the target is symmetric, a class of smaller radius eventually beats it.
Such a class exists because the bounded competitors comprise only finitely
many of the affine classes as \(p\) grows.

For the asymmetric shapes, the independent irreducible factors give
independent uniform phases, separately along either parity of \(m\), by
the preceding factor theorem. The signs \(s_g\) of their cosines are
therefore independent fair signs in the limiting distribution. The
displayed equations say exactly that every larger asymmetric shape has
positive leading correction and that the target has negative leading
correction. Strict separation of the radii makes the target the unique
winner under these signs for all sufficiently large \(m\).
Here one may apply the usual algebraic lower bound for a nonzero cosine
of an integer multiple of a non-torsion algebraic phase (Baker's
theorem), which is inverse-polynomial in \(m\) for a fixed \(p\), against
the exponentially smaller terms. With a violated equation, a larger
negative correction wins or a class of smaller radius beats the positive
correction of the target. This also rules out infinitely many exceptional
exponents in the inconsistent case. Counting the allowed sign choices
gives the stated density.
\end{proof}

\section{Many recurring classes at every fixed set size}\label{sec:many-shapes}

\begin{theorem}\label{thm:many-shapes}
For every fixed \(a\ge3\) there exists \(c_a>0\) such that for all sufficiently
large primes \(p\), at least \(c_a p^{1-1/a}\) different affine classes
of \(a\)-sets are each the unique minimizing class on a set of exponents
\(m\) of positive lower density. One can restrict throughout to even \(m\).
\end{theorem}

\begin{proof}
For \(a=3,4\) this follows from the corresponding short-shape theorems.
Fix \(a\ge5\). Put \(D=\lfloor\delta_a p^{1/a}\rfloor\) for a sufficiently
small constant \(\delta_a>0\). The key count is that masks of primitive
asymmetric \(a\)-sets in \([0,D]\) together use \(\Omega_a(D^{a-1})\)
distinct nonreciprocal factor pairs \(\{f,f^\vee\}\) \emph{unbalanced}
in at least one such mask, meaning that their two multiplicities differ.

There are \(\Omega_a(D^{a-1})\) normalized primitive asymmetric shapes:
primitive ordered exponents have positive density, since the fraction
lost to joint divisibility is at most
\(\sum_{g\ge2}g^{-(a-1)}+o(1)<1\).
Symmetric sets account for \(o_a(D^{a-1})\) choices, and reflection identifies
at most two normalized shapes. Each asymmetric mask uses an unbalanced
pair, since otherwise the mask is reciprocal.

To count repeated occurrences, fix a nonreciprocal irreducible \(f\)
and one of its roots \(\alpha\). This root has infinite multiplicative
order. If a minimal vanishing sum of powers of \(\alpha\) uses \(b\) distinct
exponents, translating its least exponent to zero gives a nondegenerate
solution of
\[
        -\alpha^{n_1}-\cdots-\alpha^{n_{b-1}}=1.
\]
The quantitative unit-equation theorem of Evertse, Schlickewei and
Schmidt~\cite{ESS} bounds the number of such solutions by a constant
depending only on \(b\): the coefficient group
\(\langle\alpha\rangle^{b-1}\) has rank \(b-1\).
Powers of \(\alpha\) have distinct exponents, so this bounds the number
of translated block shapes uniformly over \(f\).

Masks with a nonreciprocal divisor at which a proper subsum vanishes
account for only \(o_a(D^{a-1})\) choices. Partition the exponents of
such a mask into \(\ell\ge2\) minimal vanishing blocks. Every block has
size at least three, since \(\alpha\) is nontorsion. Choose the normalized
shape of one block of size \(b\), in \(O_a(D^{b-1})\) ways, and recover
\(f\) as one of its nonreciprocal irreducible factors. There are \(O_a(1)\)
choices for \(f\) by Smyth's measure bound~\cite{Smyth}. Now there are
\(O_a(1)\) normalized shapes for each remaining block by the unit-equation
theorem. Their displacements cost \(O_a(D^{\ell-1})\), as global translation
has already been removed. Since \(a\ge b+3(\ell-1)\), the exponent
\(b+\ell-2\) is less than \(a-1\). Summing over the finitely many possible
block sizes proves the assertion. On the remaining shapes the entire mask
gives a minimal vanishing sum at its chosen unbalanced factor. The same
unit-equation bound therefore permits only \(O_a(1)\) such normalized
masks per factor pair. This proves the key count.

Consider the classes in decreasing order of radius, grouping ties into
blocks, down to the smallest radius among the chosen short shapes. Every
class in this pool rectifies to a primitive shape of diameter \(O_a(D)\)
and has just the two maximizing frequencies \(\pm1\).
Section~\ref{sec:uniform-general} provides independent phase coordinates
for all distinct nonreciprocal factor pairs in the pool, on even \(m\).
The leading cosine of each shape is the real part of the character
whose exponent vector records its multiplicity differences. A balanced
factor has zero exponent.

Each block of tied radii accounts for only \(O_a(1)\) new phase coordinates.
Indeed, equality of the radii here gives equality of the integer
autocorrelations and hence of the multiset of pair distances of the
normalized shapes. The standard endpoint reconstruction in the turnpike problem (see Lemke, Skiena and Smith~\cite{Turnpike}) gives the needed bound. At most \(2^{a-2}\) normalized shapes have a prescribed
multiset: place the two endpoints first, then the greatest distance still
unexplained must be the distance from some unplaced point to an endpoint.
It gives at most two choices for that point; remove its distances to
already placed points and continue. Each mask has only \(O_a(1)\)
nonreciprocal factors, as above. The key count now guarantees
\(\Omega_a(D^{a-1})\) blocks in which a previously unused character
coordinate first has nonzero exponent.

Fix one such block and a member carrying a new coordinate. Set all old
phase angles equal to zero and vary the new angle to make this member's
cosine negative. All preceding cosines remain positive. Within a block,
two distinct affine classes cannot have identical cosine as a function
on the torus. Otherwise their character exponent vectors would agree up
to an overall sign; equality of their autocorrelations fixes the sums
of the two multiplicities in each reciprocal pair and the multiplicities
of all self-reciprocal factors. Unique factorization would then identify
the masks up to reflection. Pairwise equalities between distinct cosines
therefore have empty interior. A small perturbation gives an open set
where all earlier cosines are positive and a single member of the current
block has strictly least, negative cosine. Shrinking to a box with positive
volume inside that open set makes all strict inequalities uniform. On the
positive-density visits to this box the chosen member is the unique
minimizer for all sufficiently large \(m\), by exponential separation of
different radii. Different blocks give different winners. Substitution
of \(D\) proves the theorem.
\end{proof}

\section{Two independent phases at every prime}\label{sec:two-phases}

The first two frequencies of winning among triples can be given
uniformly in \(p\). Order the nonprogression affine classes
\(A_1,\ldots,A_h\) by decreasing \(\rho_A=\max_r |z_{A,r}|\).
The reconstruction of triples in Section~\ref{sec:finite} makes this
ordering strict.

\medskip\noindent\textbf{The two largest nonprogression classes.}
\emph{If \(h\ge3\), the densities of unique wins for \(A_1\) and
\(A_2\) are respectively \(1/2\) and \(1/4\). If \(h=2\), each
class has density \(1/2\). If \(h=1\), its density is one.}

We prove a stronger independence statement. Choose \emph{any} nonzero
frequency in each of two inequivalent nonprogression triples, dilate the
triples by these frequencies and translate each to have mean zero in
\(\mathbb F_p\). For each resulting triple \(X\), set
\[
 z_X=\sum_{x\in X}\zeta^x,\qquad
 v_X=z_X/\overline{z_X},\qquad
 c_X=\sum_{\{x,y\}\subset X}xy,\qquad d_X=\prod_{x\in X}x.
\]
Thus the elements of \(X\) are the three roots of
\(t^3+c_Xt-d_X\), and \(d_X\ne0\): a centered triple contains zero
exactly when it is an arithmetic progression. We show that \(v_X,v_Y\)
are multiplicatively independent modulo roots of unity. The first prime
with two nonprogression classes is 13. For the only smaller relevant
primes \(7,11\), all triples normalize to \(\{0,1,t\}\), and permuting
the three entries gives just the two affine classes represented by
\(t=2,3\) in either field.

Suppose \(p\ge13\) and there is a relation
\(v_X^b v_Y^{b'}=\epsilon\) with \(\epsilon\) a root of unity and
\(b,b'\) relatively prime integers. We can take a primitive relation
since a number with a power of finite order has finite order. Reduce
the relation in \(\mathbb F_p[T]/(T^{p-1})\) using the map
\[
        \zeta\longmapsto e^T
        =\sum_{j=0}^{p-2}T^j/j!.
\]
It is well-defined because \(\Phi_p(Z)=(Z-1)^{p-1}\) modulo \(p\)
and \(e^T-1\) is a multiple of \(T\). All denominators from the
\(v\)'s have constant term 3 and are invertible. Write
\(\epsilon=\pm\zeta^s\). The constant term forces the positive sign,
and the coefficient of \(T\) forces \(s=0\) because both triples are
centered.

Define the cumulants by the truncated formal identity
\[
 \log\left(\frac{1}{3}\sum_{x\in X}e^{xT}\right)
      =\sum_{j=1}^{p-2}\kappa_j(X)T^j/j!.
\]
Taking logarithms of the reduced relation and comparing its odd
coefficients gives \(b\kappa_j(X)+b'\kappa_j(Y)=0\) in \(\mathbb F_p\).
The needed values, in terms of \(c=c_X\) and \(d=d_X\), are
\[
 \begin{aligned}
 \kappa_3&=d,& \kappa_5&=5cd,\\
 \kappa_9&=d(809c^3+477d^2),&
 \kappa_{11}&=11cd(1847c^3+3753d^2).
 \end{aligned}
\]
For a direct check, take \(S_j=\sum_{x\in X}x^j\), with
\(S_0=3,S_1=0,S_2=-2c\) and \(S_j=-cS_{j-2}+dS_{j-3}\).
Logarithmic differentiation gives
\[
 3\kappa_j=S_j-\sum_{i=1}^{j-1}
       \binom{j-1}{i-1}\kappa_i S_{j-i}.
\]
The relation at \(j=3\) makes \(b,b'\) both nonzero modulo \(p\),
since \(d_Xd_Y\ne0\) and the exponents are relatively prime.
The relation at \(j=5\) then gives \(c_X=c_Y\). For \(p\ne53\) the
relation at \(j=9\) gives \(d_X^2=d_Y^2\), since
\(477=9\cdot53\). For \(p=53\), the common value \(c\) cannot vanish:
otherwise \(t^3=d_X\) would have three roots in a field in which cubing
is a bijection. As \(53\nmid 11\cdot3753\), the relation at \(j=11\)
again gives \(d_X^2=d_Y^2\). The cubic determines the triple, so
\(Y=X\) or \(Y=-X\), a contradiction.

Translations do not affect \(\eta_A=(z_{A,r}/|z_{A,r}|)^p\) and
\(\eta_A^2=v_X^p\) for the corresponding centered triple. The
independence just proved makes \((\eta_{A_1}^m,\eta_{A_2}^m)\)
equidistributed on the two-torus. The progression eventually never wins
for triples by~\cite[Theorem~5]{CPS}. Each nonprogression class with
a smaller-radius rival beats all such rivals precisely when its leading
cosine is negative, apart from finitely many exponents by
Section~\ref{sec:finite}. Thus if \(h\ge3\), \(A_1\) wins on the
negative half-circle of its phase, and \(A_2\) wins when its own cosine
is negative and the first is positive. If \(h=2\), \(A_2\) takes every
remaining win. If \(h=1\), there is only one possible eventual winner.

\subsection{A finite-field certificate for all triples through 1009}
\label{sec:triple-rank-certificate}

For a prime \(p\ge7\), choose one representative of each nonprogression
affine class of triples, and for each representative choose a frequency
of maximum nontrivial Fourier modulus. After dilation, its value at that
frequency is \(P_i(\zeta)\), where \(\zeta=e^{2\pi i/p}\) and
\(P_i(X)=1+X^{u_i}+X^{v_i}\), with \(1\le u_i,v_i<p\). We give a
certificate of multiplicative independence, modulo roots of unity, of
the phase ratios \(P_i(\zeta)/P_i(\zeta^{-1})\). Let \(q\) be the
number of representatives. Form the matrix over \(\mathbb F_p\) with
one column per representative and entries
\[
       M_{j,i}=[T^j]\log\!\big(P_i(e^T)/3\big),
       \qquad j=3,5,\ldots,p-2.
\]
All series are truncated modulo \(T^{p-1}\), so their denominators
are invertible in \(\mathbb F_p\).

\emph{Full column rank implies independence.}
Otherwise there is an integer relation modulo torsion with relatively
prime coefficients \(h_i\). Every root of unity in
\(\mathbb Q(\zeta)\) is of the form \(\pm\zeta^b\). Reduction modulo
\((1-\zeta)\) sends each ratio to \(1\), since \(p\ne3\), so
the sign is positive. In the relation, clear denominators, including
negative powers of \(X\). The resulting polynomial vanishes at
\(\zeta\) and thus is divisible by \(\Phi_p(X)\) in \(\mathbb Z[X]\).
Modulo \(p\), this polynomial is divisible by \((X-1)^{p-1}\).
Substituting \(X=e^T\) now gives the ratio identity up to
degree \(p-2\). The formal logarithm makes the right side \(bT\).
For odd \(j\ge3\), the left coefficient is
\(2\sum_i h_i M_{j,i}\). Full rank forces every \(h_i\) to be
divisible by \(p\), a contradiction. Independence of the ratios also
implies independence modulo torsion of the unit phases
\((P_i(\zeta)/|P_i(\zeta)|)^p\), since the square of each such phase
is the \(p\)-th power of the corresponding ratio.

\emph{Reproducing the certificate.}
With Python~3.8 or later and NumPy installed, run
\texttt{python3 Verify\_Triple\_Phases.py 1009}, with assertions enabled.
The program enumerates all six choices of how to send two elements
of a triple to \(0,1\). It groups the frequencies for a triple by their
three unsigned pair differences and orders the groups using
\[
   |P_i(\zeta^r)|^2=3+2\sum_{d}\cos(2\pi d/p).
\]
It checks that different affine classes have strictly different maximum
moduli, that the progression comes first, and that every maximizing
frequency of a given class gives a translation or reflection of one
maximizing image. The phase contributions from all these frequencies
therefore have the same real part after taking \(mp\)-th powers.
The program encloses the trigonometric values in rational intervals
with denominator \(2^{118}\). It obtains \(\pi\) from Machin's
arctangent identity and uses the alternating series bounds for
\(\sin(2\pi/p)\) and \(\cos(2\pi/p)\), followed by binary powering
with outward rounding. The rank calculation uses modular Gaussian
elimination. It computes the matrix rows from the logarithmic
derivative \(f'/f\), with \(f=1+e^{u_i T}+e^{v_iT}\), thereby
multiplying row \(j\) by the nonzero scalar \(j\). All integer dot
products fit within the checked signed 64-bit bounds.

For each of the 166 primes \(7\le p\le1009\) the computation verifies
rank \(q\), including rank 168 for \(p=1009\). By equidistribution,
the unique-minimization densities in decreasing order of radius
among the nonprogression classes are \(2^{-j}\) for \(1\le j<q\)
and \(2^{-(q-1)}\) for \(j=q\). Indeed the first negative leading
cosine wins, and the last class also wins when all preceding cosines
are positive. Angles arbitrarily close to a cosine zero have arbitrarily
small upper density, so the remaining Fourier terms cannot affect
these densities. For \(q=1\) the sole class has density one.

\section{Joint independence for an arbitrary collection of shapes}
\label{sec:growing-phases}

\begin{theorem}\label{thm:growing-phases}
Fix \(a\in\{3,4\}\) and \(\delta>0\). For all sufficiently large primes
\(p\), take any \(L\) pairwise affine-inequivalent asymmetric
\(a\)-subsets of \(\mathbb F_p\), with
\[
         L\le \frac{(1-\delta)\log p}{(a-1)\log\log p}.
\]
Choose any nonzero frequency separately for each set. The unit phases
of those Fourier coefficients, raised to the \(p\)-th power, are
multiplicatively independent modulo roots of unity.
\end{theorem}

The sets, their diameters, and their chosen frequencies may all vary
with the prime. In competition within such a list, using maximizing
frequencies and ordering the sets by decreasing radius yields unique
winning densities \(1/2,1/4,\ldots,2^{-(L-1)},2^{-(L-1)}\) for \(L\ge2\).
For triples in the unrestricted competition this also gives density
\(2^{-j}\) to the \(j\)-th nonprogression class for each \(j\le L\)
having a smaller-radius competitor. Indeed only the first \(j\)
asymmetric phases need to be considered to determine this frequency.

\begin{proof}
First absorb the selected frequencies by dilating the respective sets.
For each translated set include zero and concatenate all its remaining
coordinates into a single vector \(w\) of length \(d=(a-1)L\).
Choose \(Q=\lceil C\log p\rceil\), with an absolute constant \(C\)
to be fixed below. For the stated range of \(L\) and sufficiently large
\(p\), \(Q^d<p\). Divide \([0,p)^d\) into \(Q^d\) boxes of side \(p/Q\).
Two of the \(p\) residue vectors \(jw\), represented in \([0,p)^d\),
lie in one box. Subtracting their indices yields \(t\in\mathbb F_p^*\)
such that \emph{simultaneous} multiplication by \(t\) puts every coordinate
within distance \(p/Q\) of zero. Translate each resulting integer set so
that its minimum is zero. Its diameter is at most \(H=\lceil2p/Q\rceil\).
The Fourier ratios \(z/\bar z\) before and after this construction are
related by a single Galois automorphism \(\zeta\mapsto\zeta^t\) and by
individual roots of unity from translations. Hence independence of
these ratios modulo roots of unity is preserved. In particular this
rectification requires no separate Galois conjugation for the different
members of a putative relation.

For each of the \(L\) rectified sets let \(F(X)\) be the sum of its
distinct monomials and \(F^*(X)=X^{\deg F}F(1/X)\).
No resulting integer set is symmetric and no pair are translates or
reflected translates, since either event would persist modulo \(p\).
Each \(F\) has a single irreducible nonreciprocal factor \(g_F\) after
deleting the cyclotomic factors. For triples this is the theorem of
Ljunggren~\cite{Ljunggren}; for four-sets this is Mills's corrected
quadrinomial theorem~\cite[Theorem~2]{Mills}, whose exceptions have
negative constant coefficient. These assertions apply to nonprimitive
integer sets as well. All \(2L\) factors \(g_F,g_F^*\) are distinct up
to associates. Indeed a shared factor would give equal or reciprocal
ratios \(F/F^*\), since all deleted factors are reciprocal. For a
trinomial with gaps \(u<v\), the first two nonconstant terms of
\[
        F/F^*-1=(X^u-X^v)/(1+X^v+X^{u+v})
\]
recover both gaps. For quadrinomials the rational function recovers all three successive gaps of an asymmetric four-set, as proved in
Section~\ref{sec:four-shapes}.

For each oriented factor \(g\) in the list we claim
\[
       \log|N_{\mathbb Q(\zeta)/\mathbb Q}(g(\zeta))|
          \ge p\log\theta-O(H\log p),
       \qquad \theta>1,
\]
with an absolute constant. The Riemann sum estimates in
Sections~\ref{sec:uniform-triples} and~\ref{sec:four-shapes} apply to
the original polynomial \(F\) irrespective of primitivity. In detail, at
every nontrivial \(p\)-th root of unity, the modulus of a trinomial is
\(\gg p^{-1}\), by \(|1+z^u+z^v|\ge\big||1+z^u|-1\big|\).
For \(F=1+X^u+X^v+X^w\) with \(0<u<v<w\le H\), multiplying
\(F(\zeta^r)\) by \(e^{-\pi i r u/p}\) gives imaginary part
\(2\cos(\pi r(v-w)/p)\sin(\pi r(v+w-u)/p)\).
It has absolute value \(\gg p^{-2}\), since \(p\) is odd and
\(0<v+w-u<2H<p\). For either cardinality the sampled logarithm
can thus be truncated from below at \(-O(\log p)\) without changing
its values on the grid. Its variation is \(O(H\log p)\), as the
derivative of \(|F(e^{2\pi i x})|^2\) has at most \(2H\) zeros. The
integral before truncation is \(\log M(F)\ge\log\theta\) by Smyth's
Mahler measure bound~\cite{Smyth}. Removing the value at 1 costs at
most \(\log 4\).

The cyclotomic factors removed from \(F\) have unit norm at \(\zeta\).
For a trinomial \(1+X^u+X^v\), any unit-circle zero has its \(u\)-th and
\(v\)-th powers equal to the two primitive cube roots. Its order therefore
divides \(3u\) and is at most \(3H<p\). For a four-term polynomial, the
four unit summands at a unit-circle zero form two opposite pairs, so its
order divides twice a positive difference of exponents, at most \(2H<p\).
Order 1 is excluded by \(F(1)=a\). For every \(1<e<p\), the resultant
of \(\Phi_e\) and \(\Phi_p\) is 1 in absolute value: using
\(\Phi_e(X)=\prod_{b\mid e}(X^b-1)^{\mu(e/b)}\), each factor
\(\zeta^b-1\) has absolute norm \(p\), and
\(\sum_{b\mid e}\mu(e/b)=0\). This proves the claim also when the
integer exponents have common divisors.

For two different oriented factors \(g,h\) the logarithmic norm of
their ideal gcd at \(\zeta\) is at most \(\log|\operatorname{Res}(g,h)|=
O(H)\), as in Section~\ref{sec:uniform-triples}. Indeed \(h\) divides an
oriented quadrinomial or trinomial \(F_h\), and evaluation at the roots
of \(g\) bounds the resultant by
\(a^{\deg g}M(g)^H\le a^{2H}\).
Of the logarithmic mass of the valuation vector of each \(g(\zeta)\),
assign to it the coordinates where it has largest valuation, breaking
ties consistently. The mass lost is at most the sum of its overlaps
with the other \(2L-1\) columns, hence \(O(LH)\).
With \(H\le 2p/(C\log p)+1\) and \(L\le\log p\), choosing \(C\)
sufficiently large makes the mass retained strictly greater than the
mass lost in every column. The retained vectors have disjoint supports.
Thus the full valuation vectors are linearly independent, by the
triangle inequality in the \(\ell_1\) norm. The ratios \(z/\bar z\)
are products \(g_F(\zeta)/g_F^*(\zeta)\) times roots of unity, and so
are multiplicatively independent modulo roots of unity. Squaring a unit
phase gives this ratio, which proves the stated independence. The
density assertions follow by equidistribution, as in
Section~\ref{sec:uniform-triples}; for the four-set competitions here
\(p>13\) and the reconstruction result of Section~\ref{sec:finite}
ensures that the radii are distinct and the leading terms are single
cosines.
\end{proof}

\section{Questions still open}
For triples, does every nonprogression class recur at every prime? The certificates settle all primes up to 1009 and Section~\ref{sec:density-one} bounds the total number of possible exceptions on each dyadic interval of primes. Neither argument excludes a single exceptional class at a larger prime.

For arbitrary cardinalities, a class with an empty winning region can occur only finitely many times. An effective test for whether it ever occurs is still missing in general when \(\min(a,p-a)\ge6\). The single-occurrence test here applies in this range to targets of sufficiently small primitive diameter. It would also be interesting to exhibit a class that wins at least once but only finitely often, or to prove that the two lists in Problem~7 always coincide.

\paragraph{Verification and provenance.}
This is an AI-generated research draft prepared in response to the submitter's prompts. The proposed proofs and their novelty await independent human verification. The accompanying source archive includes the complete manuscript, the integer-convolution example, and the finite-field verifier with its output through 1009. For an independent check of the two main theorems, the most consequential steps are the norm and resultant estimates in Section~\ref{sec:shorttriples} and the passage from rank to actual winners in Section~\ref{sec:density-one}.

\end{document}